\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,65,99}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newtheorem*{theorem}{Theorem}
\newcommand{\F}{\mathbb F}

\newcommand{\G}{\mathrm{GWhD}}
\newcommand{\file}[1]{\texttt{#1}}
\title{\vspace{-2em}\bfseries\color{ink}Full rounds for generalized whist on $8n$ players\\ in 172 tabulated cases}
\author{Christopher Nelson\\[-1pt]\small Multitude Observatory - Multipass AI LLC\\[-1pt]
\small\href{https://orcid.org/0009-0008-1359-2574}{ORCID 0009-0008-1359-2574}}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
Abel, Finizio, Greig and Morales (2009) listed 98 possible exceptions for generalized whist on $8n$ players in teams of two and 124 in teams of four, with eight players per game. We construct schedules for 77 and 95 of these entries, respectively. Both cases at $n=197$ already follow from a resolvable design of Costa, Feng and Wang (2018). The other 170 entries, 76 for pairs and 94 for fours, appear to be new. We regroup translates of one partial round of a frame to obtain full rounds with a removable subdesign in each group. We also give a construction using the external lines of a hyperoval and a rotational starter for pairs on 152 players. The accompanying programs check every round and every pair.
\end{abstract}
\section{Result}
Let $t=2$ or $4$ and $v=8n$. A $(t,8)\,\G(v)$ consists of $v-1$ rounds, each partitioning all $v$ players into $n$ games of eight. Each game is partitioned into teams of $t$. Two distinct players must be on the same team $t-1$ times and on different teams in the same game $8-t$ times. Thus they meet seven times. This is Definition~1.1 of \cite{A} with parameter one. Repeated eight-sets are allowed.

\begin{theorem}
For every $n$ in the following set $C$, a $(t,8)\,\G(8n)$ exists for each of $t=2,4$.
\[
\begin{aligned}
C=\{&11,19,22,23,26,27,31,37,38,44,46,47,58,59,61,67,74,91,92,94,\\
&101,103,138,155,171,172,173,174,176,177,179,181,182,184,\\
&187,188,191,195,197,199,202,206,223,227,229,234,235,243,\\
&251,299,307,310,319,327,331,332,333,334,339,340,341,346,\\
&354,366,367,373,374,380,385,389,391,398,411,415,460,462\}.
\end{aligned}
\]
There is also such a design for $t=2$ at $n=231$, and for $t=4$ at
\[
\begin{gathered}
76,79,86,124,165,175,185,189,198,318,326,330,336,\\
343,362,363,370,394,414.
\end{gathered}
\]
\end{theorem}

Each $(t,n)$ counts once in Tables 9 and 10 of \cite{A}, pp.~92--93, according to its team size. The 76 common values give $76+1=77$ entries for pairs and $76+19=95$ for fours. At a common value we may use two different schedules, as we do on 152 players.

\newpage
\subsection*{Earlier results and the two tables}
A resolvable $(8n,8,1)$ design partitions its blocks into parallel classes, each a partition of the players into eight-sets. Each pair lies in exactly one block. For either team size, play the seven rounds of the eight-player schedule of \cite[Example~3.4]{A} on each block, in parallel within a class. Each player meets seven others per class in the original design, so the result has $7\cdot(8n-1)/7=8n-1$ rounds. Each pair takes its partner and opponent counts from its unique block. See also \cite[Theorem~17.6]{P} for this construction.

Costa, Feng and Wang~\cite{C} constructed such resolvable designs on 1576 and 624 points. Thus both entries at $n=197$ already follow from their work. We include them because the translation construction in Section~2 gives both directly. Their second design also settles $n=78$ in Table~10, outside our theorem.

This route requires $n\equiv1\pmod7$. The other values satisfying this condition in either table are $22,92,155,176,183,330,414$. For these, $(n-1)/7$ lies in the exception list of Miller, Valkov and Abel~\cite[Theorem~3(4)--(5)]{M} for resolvable designs with block size eight and index one. Searches of citing papers, arXiv and Hexagon revealed no other prior construction for the entries of our theorem. Some full texts were unavailable, and results under different terminology may have escaped the search. We make no claim of priority.

\subsection*{Coverage by construction}
We count each schedule under its final construction. For example, the product for $n=171$ uses the starter on 152 players. The two truncations for $n=327$ use different fields.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Construction & Table 9, pairs & Table 10, fours\\ \midrule
Translation on 8, 16 or 32 labels & 50 & 60\\
Translation on 120 labels & 1 & 1\\
Starter on 152 players & 1 & 0\\
Products & 8 & 12\\
Lines & 7 & 7\\
Inflated frames & 6 & 7\\
Truncations & 4 & 8\\ \midrule
Total verified & 77 & 95\\
Already implied by \cite{C} & 1 & 1\\
Apparently new & 76 & 94\\ \bottomrule
\end{tabular}
\end{center}

Our theorem leaves 21 entries of Table~9 and 29 of Table~10 untreated. Accounting also for $n=78$ leaves 21 and 28, respectively. For pairs the remaining values are
\[
\begin{gathered}
3,20,21,24,28,30,39,42,55,60,69,70,93,\\
180,183,186,203,220,230,371,426.
\end{gathered}
\]
For fours add $7,56,75,77,110,213,231$ to this list. We draw no conclusion about existence or nonexistence in these remaining cases.

\newpage
\section{Turning partial rounds into full rounds}
The existence proof is finite. Sections 2--5 explain how the witnesses are made. Section 6 specifies a direct check of the entire theorem, independent of the construction arguments.

Call a design \emph{nested} if consecutive pairs and consecutive fours in the same ordered games work simultaneously. We record multiplicities in the order
\[
(\text{same game},\ \text{same four},\ \text{same pair}).
\]
The target is $(7,3,1)$. A \emph{frame} on disjoint groups has no game meeting a group twice, and gives the required counts across groups. For each group of size $h$ it has $h$ partial rounds, each partitioning the complement of that group.

\subsection*{Labels and weights}
Use $h$ labels and $h$ classes, each a partition of the labels. A single block has eight labels split into two fours and matched within fours. A double block has four labels with a matching and a type $A_1,A_2$ or $B$. For two distinct labels in a block let $p$ indicate that they are matched and, in a single block, let $f$ indicate that they share a four. Require that the following contributions sum to $(7,3,1)$ for each pair over all its common blocks.
\[
\begin{array}{c|cccc}
\text{block}&\text{single}&A_1&A_2&B\\ \hline
\text{contribution}&(1,f,p)&(2,2p,0)&(2,2p,p)&(2,1,p)
\end{array}
\]
Each label must occur in one $A_1$, two $A_2$ and four $B$ blocks. We require a class entirely of singles.

Take an abelian group $D$ of odd order $q$ with four endomorphisms $d_i$ such that each $d_i$ and all $d_i\pm d_j$ for $i\ne j$ are invertible. A player is $(a,x)$ with label $a$ and $x\in D$. Equal second coordinates define groups. A matched pair assigned index $i$ uses the two coordinates $\pm d_i(s)$ in a single block.

Fix these indices and the signs in each single block, and use every $s\ne0$. The four pairs use four different indices. In each double block fix a different $i$ for each label, using both signs of $d_i(s)$ on that label. Take just one $s$ from each $\{s,-s\}$. If the label matching is $ab,ce$, write $a^+$ for the positive copy, and similarly for the others. The vertical bar separates fours and parentheses indicate pairs.
\[
\begin{array}{c@{\qquad}c|c}
 A_1 &(a^+a^-)(b^+b^-)&(c^+c^-)(e^+e^-)\\
 A_2 &(a^+b^+)(a^-b^-)&(c^+e^+)(c^-e^-)\\
 B &(a^+b^+)(c^+e^+)&(a^-b^-)(c^-e^-)
\end{array}
\]
Every class covers each label once at each nonzero coordinate. All eight coordinates in a game differ by invertibility and odd order. Translating by each $y\in D$ in the second coordinate gives partial rounds missing just group $y$.

\newpage
\subsection*{Counting and regrouping}
For two distinct labels in a single block the coordinate difference runs once through $D\setminus\{0\}$, including for a matched pair since $2d_i$ is invertible. Translation then produces each prescribed pair of players in different groups exactly once. In a double block, equal signs give all nonzero differences once and opposite signs do so once more. Indeed the two choices of the first sign complete the half-set in either calculation. Reading the teams gives precisely the weights above. For equal labels the two copies give every nonzero difference up to sign once, via $2d_i$. Such a pair shares a four in types $A_1,A_2$ and is matched only in $A_1$. This proves the frame counts.

Now remove all translates of one all-single class. For each fixed nonzero $s$, play together its games for that $s$ over \emph{all} blocks of the class and all $y$. Before translation each label appears exactly once, so this is a full round. In the other $h-1$ partial rounds missing group $y$, insert the rounds of a nested design on that group. This gives
\[
q(h-1)+(q-1)=hq-1
\]
full rounds. Counts across groups are unchanged. Each group contains its own design in $h-1$ distinct rounds and its removal leaves those rounds missing exactly that group.

\subsection*{Finite data and direct applications}
For $h=8,16$ we take the classes used for one resting player in \cite{N}. For $h=32$ the file \file{plane32.json} gives 32 records $(S,\text{type},U,d)$ on binary vectors written as integers. Adjoin zero to $S$ and use its cosets as blocks. Type 8 means singles, split by cosets of $U\cup\{0\}$. Other types mean double blocks and ignore $U$. Match by XOR with $d$. There are seven classes of doubles and 25 of singles. The function \file{label\_conditions} sums the displayed weights for every label pair. Internal schedules at these three sizes come from \cite[Examples 3.4--3.6]{A}.

For the direct cases take $h=8\cdot 2^{\nu_2(n)}$ and $q=8n/h$, where $\nu_2$ is the exponent of 2. Use a direct product, one prime coordinate for each prime factor at least 11 with multiplicity, with maps $1,2,3,4$ acting by multiplication. The remaining factor, when present, is $9,27$ or $243$. On the corresponding ternary vector space take $I,T,I+T,I-T$, with $T$ the companion matrix of $X^2+1,X^3-X+1$ or $X^5-X+1$, respectively. Each polynomial has no root in $\F_3$. Hence $T$ has no scalar eigenvalue and every nonzero linear combination of $I,T$ is invertible. The four directions are distinct. The program also checks the requisite permutations.

This rule supplies 110 entries. Apply it to all cases of the theorem except those assigned below to the 120-label construction, the starter, products, line construction and frame fillings. In particular $n=19$ for fours uses $h=8,q=19$.

\newpage
\subsection*{A template on 120 labels}
For $n=195$ in both readings take $h=120$ and $q=13$. We use the dual of the Seiden construction described in \cite[Lemma 7.5]{A}. In the projective plane over $\F_{16}$ take
\[
K=\{(1,x,x^2):x\in\F_{16}\}\cup\{(0,1,0),(0,0,1)\}.
\]
Every line meets $K$ in zero or two points. Indeed, substitution in the line equation gives a quadratic with either zero or two distinct roots if both the linear and quadratic coefficients are nonzero. If exactly one is nonzero, there is one affine solution and one point at infinity. The line at infinity accounts for the remaining case.

Use the $273-\binom{18}{2}=120$ external lines as labels. Each point outside $K$ lies on nine secants and eight external lines. Those eight lines form a block. Two labels have exactly one common block, at their intersection. For a fixed point of $K$, each of its 17 secants gives a parallel class from its 15 points outside $K$, since every external line meets the secant exactly once.

Choose one parallel class. On each of its 15 blocks put the eight-label construction, in parallel, producing eight classes. For each other parallel class, repeat its partition with the seven team assignments from the nested design on eight. This gives $8+16\cdot7=120$ classes. Labels in different initial blocks receive the required weights in exactly one of the 16 repeated partitions. Those within a block receive them from the eight-label construction. For the internal design repeat \emph{all} 17 partitions with those seven assignments. This explains the repeated eight-sets in this witness.

\section{A starter and three product resolutions}
\subsection*{Pairs on 152 players}
Work on $\F_{151}\cup\{\infty\}$. Use the first row below once, then each remaining row multiplied by $1,32,118$ modulo 151. Columns $1,2$ form a team, as do $3,4$ and so on.
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
\infty&0&1&70&32&126&118&106\\ \midrule
56&87&136&68&139&40&82&58\\
83&77&99&150&60&41&103&123\\
5&30&95&8&146&79&45&71\\
17&63&31&129&101&84&96&80\\
23&141&117&24&109&98&138&145\\
11&16&113&2&22&4&107&92
\end{array}
\]
These 19 games partition the players. Among ordered finite pairs the 150 nonzero differences each occur once for partners and six times for opponents. Both tests use just the displayed rows after multiplication. Translating by every field element therefore gives the result, since the partner and six opponents of $\infty$ also translate through every finite player. This starter serves $n=19$ for pairs and enters six further constructions.

\newpage
\subsection*{Resolving products}
We specify the uses of \cite[Lemma 7.8]{A}. A resolvable transversal design of order $M$ here is an array of $M$ classes of $M$ rows of length eight. Each column in each class is a permutation, and any two columns over the entire array give all ordered pairs once. A class can be made diagonal (all rows constant) by permuting symbols separately in the columns. Replacing a game by this array on fibers of size $M$ preserves each cross-fiber meeting exactly once for each choice of the two fiber coordinates. The positions, hence the team relation, are retained.

\paragraph{Full by full.} Inflate each round by each class, then play the internal fiber schedules in parallel. Each fiber is a removable subdesign. In particular inflate the designs at $n=22,23$ by eight to obtain $176,184$ for both readings.

\paragraph{One bye inside each fiber.} A one-bye schedule of order $Q=8u+1$ has $Q$ rounds, one missing each player, with the same pair counts. Inflate a full design using order $Q$, reserving the diagonal class on just one round. In each of $Q$ final rounds play the same one-bye round in every fiber and use the reserved round on the resting layer. This gives $n=171$ for pairs from $152\cdot9$, and the auxiliary order $136$ from $8\cdot17$.

\paragraph{One bye in the outer design.} Inflate the $Q$ near-rounds by the $M-1$ nondiagonal classes, completing each with a different internal round in the missing fiber for that bye. There remain $Q-1$ rounds to assemble from the diagonal blocks. Write $M=8m$. We may permute the last digit in $8b+j$ separately at every position of every outer game, provided we use that permutation throughout its array.

If the outer games split into sets of $Q$ games in which each player appears eight times, number those appearances $0,\ldots,7$ for each player in each set. Add the appearance number to $j$ modulo 8. At fixed $j$ take all transformed diagonal rows with that digit over the set and all $b$. Each player receives all eight digits once, giving a full round. The $u$ sets give $8u$ rounds, for a total of $Q(M-1)+8u=QM-1$. The cyclic 33-player pairs starter gives such sets by translation. For the one-bye schedules on $177,185,385$ from \cite{N}, a group of size $8r$ contributes $r$ sets. Combine each translate orbit of an internal base game on the group plus the common point with eight partial rounds missing that group. Every player then appears eight times. The program also verifies the partition of the game occurrences.

\begin{center}\small
\begin{tabular}{@{}rrll@{}}
\toprule
$Q$ & $M$ & resulting $n$ & teams\\ \midrule
177 & 8, 16 & 177, 354 & both\\
185 & 8, 16 & 185, 370 & fours\\
385 & 8 & 385 & both\\
33 & 56, 112 & 231, 462 & pairs\\
33 & 40, 48, 80, 88, 112 & 165, 198, 330, 363, 462 & fours (next page)\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\paragraph{The last row of the product table.}
The one-bye schedule on 33 for fours in \cite{N} has a distinguished round missing a fixed point. Its games are right cosets $Hk$ in the generalized quaternion group of order 32, where $H=\{h_0,\ldots,h_7\}$ is the subgroup of order eight used in \file{frames.py}. In position $d$ (numbered from zero, holding $h_d k$) of a coset game send digit $a$ to $c$ defined by $h_c=h_dh_a^{-1}$. This is a permutation in $a$. Leave the other games unchanged.

Index the last 32 rounds by $r=h_a k$. For each $b$ and digit $c$, use on layer $8b+c$ the near-round missing $h_c r$. Fill the eight omissions with the transformed diagonal row of game $Hk$ for $8b+a$, since $h_c r=h_d k$. At fixed $c$ the missing group element ranges once over the whole group, and every diagonal row of every coset game is used once. This completes the resolution.

\section{Combining designs on lines}
The following explicit form of \cite[Lemma 7.9]{A} includes the cases in the table. Take a starter for $q+1$ players on an additive group $D$ of size $q$ and a fixed point, so its $q$ translates form a full design. Choose $s$ games including the one with the fixed point. Mark their $8s-1$ finite entries $A$. Take $8m$ levels, each a copy of $D$, with additive automorphisms $L_i$ such that $L_i-L_j$ is invertible for $i\ne j$.
Adjoin $I=\{\infty\}\cup\{P_a:a\in A\}$. Use each level together with $\infty$, the set $I$, and the lines
\[
\{(i,L_i(a)+b):1\le i\le8m\}\quad (a,b\in D),
\]
adjoining $P_a$ when $a\in A$. These sets partition pairs. Two points on distinct levels determine the slope by subtraction, and each point on a level lies on just one line of each slope.

For each marked slope play one of the $8s-1$ rounds on $I$ together with the near-round missing $P_a$ on each line of that slope. Next, for each $(i,b)$, play the marked games on level $i$ by applying $L_i$ and adding $b$, keeping $\infty$ fixed. On every marked line with intercept $b$ play the near-round missing its point on level $i$. Those omitted points are exactly the finite players in the marked games. At fixed $b$ each $L_i$ permutes $D$, so the unmarked lines at $b$ partition the rest. For the first $8m-1$ choices of $i$ use successive rounds of a full design on each such line. For the last choice use all unmarked games on \emph{every} level, applying its own map and adding $b$. These cover precisely the remaining players. Each level thus gets all translates of its starter, and each other set gets its complete schedule. The $8s-1+8mq$ rounds give $n=mq+s$.

\begin{center}\small
\begin{tabular}{@{}rrlll@{}}
\toprule $q$ & $m$ & $s$ & $n$ & teams\\ \midrule
151 & 1 & 4 & 155 & pairs\\
151 & 2 & 5, 8, 17 & 307, 310, 319 & pairs\\
47, 79, 79, 103 & 4 & 1, 2, 10, 2 & 189, 318, 326, 414 & fours\\
127, 343, 343 & 1 & 11, 23, 37 & 138, 366, 380 & both\\
\bottomrule
\end{tabular}
\end{center}

\newpage
For prime $q$ use multiplication by $1,\ldots,8m$. At $343$ use $\F_7^3$ and the six nonzero scalar maps together with $T,T+I$, where $T(a,b,c)=(2c,a,b)$ and $I$ here denotes the identity. Since $T^3=2I$ and 2 is not a cube in $\F_7$, the difference tests hold. The starter on 344 follows \cite[Lemma 3.9]{A}. At 128 the starter consists of consecutive groups of eight binary vectors, with nonzero vectors labelled by logarithms for $X^7+X+1$ and zero labelled $\infty$. The function \file{pg\_starter} tests the full developments at both sizes.

\section{Frame fillings}
Adjoin $e$ extra players to a frame. On each group of size $g$ together with the extras take a full design, requiring in all but the last a removable subdesign on the extras. Its games occupy $e-1$ rounds, covering the extras completely in each. Delete them. This leaves $g$ full rounds to complete the frame rounds missing the group, and $e-1$ rounds missing the extras. For the last group take any $g$ rounds to complete its frame rounds. Play its remaining $e-1$ rounds alongside the corresponding incomplete rounds of all other groups. Thus only the last filling accounts for pairs of extras. Every other pair belongs to one filling or the frame.

\paragraph{Inflation.}
Inflating each frame game by a resolvable array of order $m$ multiplies group sizes and partial round counts by $m$. The table gives the original type, $m$, the number $e$ of extras, and the resulting $n$. The fillings are from Section 2, except for $343$, where we use Section 4 at $(q,m,s)=(31,1,2)$ with its removable set of 16 points. Type $1^u$ is the field one-bye design \cite[Theorem 3.8]{A}.
\[
\begin{array}{cccll}
\toprule
\text{type}&m&e& n&\text{teams}\\\midrule
1^9,1^9,1^{41}&80,160,80&8,16,8&91,182,411&\text{both}\\
16^{13},16^{13},16^{23}&9,13,9&8&235,339,415&\text{both}\\
8^{11}&31&16&343&\text{fours}\\\bottomrule
\end{array}
\]
\paragraph{Truncation.}
Evaluate every affine function at $u+1$ distinct elements of the field of order $m$. Keep $u$ columns whole and truncate the last to $s-w$ symbols. Each surviving pair from distinct columns lies in one row. Replace symbols by eight players each, and a row of length $k$ by a frame of type $8^k$. Concatenate the eight partial rounds at a symbol across its incident rows, matching equal round indices. The pair property makes each such round a partition outside that symbol's column. Adjoin $8w$ extras. The first $u$ fillings use $8(m+w)$ players, and the last uses $8s$. Thus $n=um+s$. The retained size $s-w$ is important when applying \cite[Lemma 7.10]{A}.

\newpage
\begin{center}
\begin{tabular}{@{}rrrrrll@{}}
\toprule
$n$ & $u$ & $m$ & $w$ & $s$ & teams & first filling\\ \midrule
155 & 9 &16&1&11& fours & $8\cdot17$\\
310 & 9 &32&2&22& fours & $16\cdot17$\\
460 & 9 &49&7&19& pairs & $8\cdot56$ product\\
460 & 9 &47&1&37& fours & $48\cdot8$ product\\
174 &10&16&1&14& both & $8\cdot17$\\
175 &10&16&1&15& fours & $8\cdot17$\\
327 &10&32&2&7& pairs & $16\cdot17$\\
327 &10&31&1&17& fours & $32\cdot8$ product\\
336 &10&32&2&16& fours & $16\cdot17$\\
\bottomrule
\end{tabular}
\end{center}
The last column counts players. Unmarked fillings there are from Section 2 with $q=17$. Last fillings use the schedules already described or the small data in the programs. At $174$ the order-112 ingredient from \cite[Appendix I]{A} uses crossed pairs in the pairs reading, so we store separate outputs. At $175$ use the internal order-120 design. At $336$ inflate 16 by eight.

For $340$ in both readings use eleven columns at $m=31$ and retain 30 symbols in each of the last two. Row lengths are 9, 10 and 11. The nine whole columns use the $32\cdot8$ product and both other columns use the $8\cdot31$ design of Section 2. Use eight extras, deleting their subdesign in all but the last column. This gives $9\cdot31+2\cdot30+1=340$.

The frame of type $8^{11}$ is the frame before regrouping in Section 2. For types $8^9,8^{10}$ delete a point from the projective plane of order 8 or the affine plane of order 9, respectively, using the lines through that point as groups. On each remaining line play a one-bye design on nine. Collect the games by resting point. Every point outside the resting point's group lies on exactly one such line with it, as required.

\subsection*{Sources of finite inputs}
The one-bye code and label data are adapted from \cite{N}. The small starters and the order-112 schedule use \cite[Section 3 and Appendices I--III]{A} and the data in Section 3 above. For the resolvable arrays of orders 40, 48, 56, 80 and 112 we use numerical data from the SageMath tables \cite{S}. Translating a column of a difference matrix gives a parallel class, since each coordinate visits every symbol. Distinct coordinate differences over all columns give the ordered pair property. Order 88 uses the product of orders 8 and 11. At 160 we use ten base columns extended by a binary hyperplane as in \cite[Example 4.1]{A}, with our data in \file{rtd160}. The programs include all numerical inputs and test every two-column projection of the resulting arrays.

\newpage
\section{Verification of the theorem}
From the accompanying \file{anc} directory, with Python and NumPy (tested with Python 3.13.5 and NumPy 2.4.6), run
\begin{verbatim}
    python -B verify.py
\end{verbatim}
The script needs no search, network access or outside design library. To write out just the two witnesses at 152 players, run
\begin{verbatim}
    python -B verify.py 19 --export examples
\end{verbatim}
Each \file{t<t>\_n<n>.npy} is a three-dimensional integer array indexed by round, game and position, starting at zero. The two lists in \file{verify.py} specify the theorem via \file{COMMON}, \file{FOURS} and the extra pairs case 231. The generating modules are \file{products.py}, \file{frames.py}, \file{translations.py}, \file{fillings.py} and \file{extensions.py}.

\begin{proof}[Finite verification]
For each indicated $(t,n)$, \file{count.py} requires shape $(8n-1,n,8)$, integer entries and each flattened round to sort to $0,\ldots,8n-1$. It then visits the 28 unordered pairs of positions of each game. Positions $i,j$ are partners precisely when $\lfloor i/t\rfloor=\lfloor j/t\rfloor$. For players $x<y$ the counter index is $y(y-1)/2+x$. The intervals for successive $y$ are contiguous and disjoint, covering exactly $\binom{8n}{2}$ cells. The two passes require all partner counts to equal $t-1$ and all opponent counts to equal $8-t$. The indexed additions accumulate repetitions. Signed 32-bit integers suffice since $v\le3696$, the index products are less than $v^2$, and each pair can contribute at most once per round.

Every case passed. A \file{PASS} line gives $t,n$, rounds, games, pairs and a SHA-256 digest of the row-major little-endian signed 32-bit entries. The digest identifies the output and plays no role in the proof. The totals, counting each reading separately, are
\begin{verbatim}
    TOTAL 2 77 131555 38168970 152675880
    TOTAL 4 95 168353 49537312 198149248
\end{verbatim}
These checks give exactly the defining conditions in Section 1 for each listed case.
\end{proof}

This computer-assisted proof depends on the finite checks in Python and NumPy. It has no formal verification. It establishes existence only at the stated team sizes and makes no claim of uniqueness, simplicity or common symmetry. In fact, 51 of the 77 schedules for pairs and 61 of the 95 for fours repeat at least one eight-set, ignoring the division into teams.

\newpage
\subsection*{How the work was made}
Multitude, an autonomous AI research system, produced the constructions and text. Google Gemini 4 Neon found the 152-player starter for pairs, the first products and the final hyperoval and truncation applications. OpenAI GPT-6.3 Astra developed the regrouping of translates, the 32-label data and further applications, assembled the programs and wrote the manuscript. Each of these two model families checked the other's batches with a separately written counter.

Anthropic Claude Fable 5.2 independently checked the combined theorem by counting the rounds and pair relations in all 172 expanded schedules with a separate program. That check covered the schedules and the tabulated cases. It did not audit every step of the construction arguments. It also identified the two entries implied by the work of Costa, Feng and Wang.

These are checks by AI models. No human referee has assessed the work. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.


\begin{thebibliography}{9}
\bibitem{A}
R.~J.~R. Abel, N.~J. Finizio, M. Greig and L.~B. Morales,
Existence of $(2,8)$ GWhD$(v)$ and $(4,8)$ GWhD$(v)$ with $v\equiv0,1\pmod8$,
\emph{Designs, Codes and Cryptography} \textbf{51} (2009), 79--97.
\href{https://doi.org/10.1007/s10623-008-9245-z}{doi:10.1007/s10623-008-9245-z}.
\bibitem{C}
S. Costa, T. Feng and X. Wang,
Frame difference families and resolvable balanced incomplete block designs,
\emph{Designs, Codes and Cryptography} \textbf{86} (2018), 2725--2745.
\href{https://doi.org/10.1007/s10623-018-0472-7}{doi:10.1007/s10623-018-0472-7}.
\href{https://arxiv.org/abs/1709.08947}{arXiv:1709.08947}.
\bibitem{M}
A. Miller, I. Valkov and R.~J.~R. Abel,
Combinatorial solutions to the social golfer problem and the social golfer problem with adjacent group sizes,
\emph{Symmetry} \textbf{18} (2026), no.~2, 269.
\href{https://doi.org/10.3390/sym18020269}{doi:10.3390/sym18020269}.
\bibitem{N}
C. Nelson, \emph{Whist designs with games of eight and one resting player: thirty-six open cases},
\href{https://github.com/cbnnexus/whist-designs-games-of-eight/tree/9f4137bcaf3bbcc0480b6edd115e683079435dfd}{source and data, revision \texttt{9f4137b}}.
\bibitem{P}
P. Nematollahe, \emph{Balanced Multi-Party Tournament Designs},
Wayne State University, \href{https://digitalcommons.wayne.edu/honorstheses/97/}{Honors College Theses 97} (2026).
\bibitem{S}
The Sage Developers, \href{https://github.com/sagemath/sage/blob/develop/src/sage/combinat/designs/database.py}{SageMath combinatorial designs database},
\file{OA\_9\_40}, \file{DM\_48\_9\_1}, \file{DM\_56\_8\_1}, \file{OA\_11\_80} and \file{OA\_15\_112}.
\end{thebibliography}
\end{document}